\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\vb}{\bar v}

\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}

\newcommand{\hh}{\hat h}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\jap}[1]{\langle #1\rangle}

\allowdisplaybreaks[1]

\title{Energy transfer in a three-field wave system\\ with a fast component, II:\\ breakdown of the short-time law}
\author{Zhisong He\\[2pt]\small Independent researcher}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We continue the study of a cubically coupled system on the three-dimensional torus consisting of a unit-speed wave field $u$, a fast wave field $v$ of speed $s\gg1$, and a Klein--Gordon type control field $\phi$, with $u(0)=u_t(0)=0$. In the companion paper the energy $E_u$ transferred to the slow field was shown to be of sharp order $s^{-1/2}$ on time windows of length $O(s^{-1/2})$, with a constant given by a universal function $\hat v$ of the window length. Here we prove $\hat v(\ell)\ge c\,\ell^{1/2}$. Hence $s^{1/2}\sup_{t\le T}E_u\to\infty$ for every $T>0$, every energy budget, and already for data with $v(0)=0$ (but $v_t(0)\ne0$): the short-time law does not extend to fixed intervals. Quantitatively, $\sup_{t\le T}E_u\ge c\,s^{-17/36}$, attained at times of order $s^{-4/9}$. The mechanism is coherent radiation: near the edge of a parametric instability interval the control field carries waves of group velocity exactly one whose second harmonic is phase-matched with $u$. The quantitative bound combines a Floquet--Bloch analysis of the linearised dynamics, which grows only polynomially on the relevant frequencies, with a topological shooting argument that removes the exponentially unstable directions.
\end{abstract}


\tableofcontents

\section{Introduction and main results}\label{sec:intro}

\subsection{The model}
On $\T^3=(\R/2\pi\Z)^3$, $V=(2\pi)^3$, consider the real-valued system
\begin{equation}\label{eq:system}
u_{tt}-\Delta u=g^2\phi^2W,\qquad s^{-2}v_{tt}-\Delta v=-g^2\phi^2W,\qquad \phi_{tt}-\Delta\phi+m^2\phi=-g^2\phi W^2,\qquad W=v-u,
\end{equation}
where $g\neq0$ and $m\ge0$ are fixed and $s\ge1$ is the ratio of the two wave speeds. The conserved energy is
\begin{equation}\label{eq:energy}
H=\frac12\int_{\T^3}\Big(u_t^2+|\nabla u|^2+s^{-2}v_t^2+|\nabla v|^2+\phi_t^2+|\nabla\phi|^2+m^2\phi^2+g^2\phi^2W^2\Big)\,dx.
\end{equation}
Write $E_u(t)=\frac12\int(u_t^2+|\nabla u|^2)$, $\bar f=V^{-1}\int f$ for the spatial mean. We always assume $u(0)=u_t(0)=0$. The energy \eqref{eq:energy} controls $\nabla v$ and $s^{-1}v_t$ but not $\vb$. This is why we parametrise the data by a zero-mode budget.

We study \eqref{eq:system} as a model problem; the motivation, and a larger class of couplings, are discussed in~\cite{PaperI}. The energy does not control the spatial mean of the fast field, which behaves like a particle with inertia $V/s^2$ and oscillates on the time scale $s^{-1/2}$. The question here is what happens after many of these oscillations: does the energy transferred to $u$ stay of the order reached during the first few, or can the contributions add up?

\subsection{Data classes}
Fix $H_*>0$ and $M_*>0$. For $Z\in[0,\infty]$, let $D_s(Z)$ be the set of smooth initial data satisfying
\begin{equation}\label{eq:class}
u_0=u_1=0,\qquad H\le H_*,\qquad \|\phi_0\|_2\le M_*,\qquad |\vb_0|\le Z;
\end{equation}
the data may depend on $s$. If $m>0$ then $\|\phi_0\|_2\le\sqrt{2H_*}/m$ automatically and one may take $M_*=\sqrt{2H_*}/m$; if $m=0$, $M_*$ is an independent budget.
The data used for lower bounds may depend on $(s,t)$. Unless stated otherwise, constants $C,c$ depend only on $(g,m,H_*,M_*)$ and the torus, and not on $s,t,Z$ or the data.

\subsection{Notation}
$A\lesssim B$ means $A\le CB$ and $A\asymp B$ means $A\lesssim B\lesssim A$, with constants as above. $\|\cdot\|_p$ is the $L^p(\T^3)$ norm. $|D|=\sqrt{-\Delta}$.

\subsection{The short-time law}
The following results are proved in the companion paper~\cite{PaperI}. We use the \emph{effective system}
\begin{equation}\label{eq:ES}
U_{\tau\tau}-\Delta U=g^2b\Phi^2,\qquad \Phi_{\tau\tau}-\Delta\Phi+g^2b^2\Phi=0,\qquad Vb''=-g^2bN,\qquad N=\|\Phi\|_{L^2(\R^3)}^2,
\end{equation}
on $\R^3$, with $U(0)=U_\tau(0)=0$ and conserved effective energy $\cH=\frac12\int_{\R^3}(\Phi_\tau^2+|\nabla\Phi|^2+g^2b^2\Phi^2)\,dy+\frac V2b'^2$. With $\hat b=gb$, $\hat\Phi=gV^{-1/2}\Phi$ and $\hat U=gV^{-1}U$ it becomes the parameter-free system
\begin{equation}\label{eq:ESn}
\hat U_{\tau\tau}-\Delta\hat U=\hat b\hat\Phi^2,\qquad\hat\Phi_{\tau\tau}-\Delta\hat\Phi+\hat b^2\hat\Phi=0,\qquad\hat b''=-\hat b\|\hat\Phi\|_2^2,
\end{equation}
with normalised energy $\hh=\frac12\int(\hat\Phi_\tau^2+|\nabla\hat\Phi|^2+\hat b^2\hat\Phi^2)+\frac12\hat b'^2=(g^2/V)\cH$. The map $(\hat\Phi,\hat b,\hat U)(\tau,y)\mapsto(\lambda^{-5/2}\hat\Phi,\lambda^{-1}\hat b,\lambda^{-4}\hat U)(\tau/\lambda,y/\lambda)$ preserves \eqref{eq:ESn}; it multiplies $\hh$ by $\lambda^{-4}$, $\cE_{\hat U}=\frac12\int(\hat U_\tau^2+|\nabla\hat U|^2)$ by $\lambda^{-7}$ and the length of a time window by $\lambda$. Let $\hat v(\ell)$ be the supremum of $\sup_{\tau\le\ell}\cE_{\hat U}(\tau)$ over data $(\hat\Phi_0,\hat\Phi_1,\hat b_0,\hat b_1)\in H^1\times L^2\times\R^2$ with $\hh\le1$, $\hat b_0=0$ and $\hat U(0)=\hat U_\tau(0)=0$.

\begin{theorem}[{\cite[Theorems~1.2(b) and~1.4, Proposition~7.3]{PaperI}}]\label{thm:short}
\begin{enumerate}[label=(\alph*)]
\item For every fixed $L\ge1$ there are $c_L,C_L,s_L$ with $c_Ls^{-1/2}\le\sup_{d\in D_s(Z)}\sup_{0\le t\le Ls^{-1/2}}E_u(t;d)\le C_Ls^{-1/2}$ for $s\ge s_L$ and all $Z\in[0,\infty]$.
\item For every fixed $L>0$ and fixed $Z\in[0,\infty)$,
\[
\lim_{s\to\infty}s^{1/2}\sup_{d\in D_s(Z)}\sup_{0\le t\le Ls^{-1/2}}E_u(t;d)=|g|^{3/2}V^{1/4}H_*^{7/4}\,\hat v\big((g^2H_*/V)^{1/4}L\big).
\]
\item $\hat v$ is nondecreasing, and there are absolute constants $c,C,\ell_0^*>0$ with $\hat v(\ell)\le C\ell^3$ for all $\ell>0$ and $\hat v(\ell)\ge c\ell^3$ for $0<\ell\le\ell_0^*$.
\end{enumerate}
\end{theorem}

Thus in the critical window $t\lesssim s^{-1/2}$ the order $s^{-1/2}$ is sharp, and the constant is governed by $\hat v$. In~\cite{PaperI} these results are proved for a class of coupling potentials that contains $\frac12g^2\phi^2W^2$, together with a phase diagram in $(t,Z)$ and other exponents for potentials that grow more slowly in $W$; this is not needed here, except in the comment after Corollary~\ref{cor:nofixed}.

\subsection{Main results}
\begin{theorem}[Unbounded growth]\label{thm:vhat}
There is an absolute constant $c>0$ with $\hat v(\ell)\ge c\,\ell^{1/2}$ for $\ell\ge1$.
\end{theorem}

So the constant in the critical window deteriorates as the window grows, and this rules out the order $s^{-1/2}$ on any fixed interval. The next theorem makes this quantitative for windows whose length $L$ grows with $s$.

\begin{theorem}[Breakdown beyond the window]\label{thm:breakdown}
For all $g\ne0$, $m\ge0$, $H_*>0$ and $M_*>0$ there exist $c,c_1>0$ and $s_0$ such that for $s\ge s_0$ and $1\le L\le c_1s^{1/18}$,
\begin{equation}\label{eq:breakdown}
\sup_{d\in D_s(0)}\ \sup_{0\le t\le Ls^{-1/2}}E_u(t;d)\ \ge\ c\,L^{1/2}s^{-1/2}.
\end{equation}
For $L$ larger than a constant, the data can be chosen with $v(0)=0$ and $\|\phi_0\|_2\le Cs^{-1/2}$; the spatial mean of $v_t(0)$ is then of order $s$, and the zero mode carries a fixed fraction of the energy.
\end{theorem}

\begin{corollary}[No uniform $s^{-1/2}$ bound on {$[0,T]$}]\label{cor:nofixed}
Let $T>0$ and $Z\in[0,\infty]$.
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\lim_{s\to\infty}\ s^{1/2}\sup_{d\in D_s(Z)}\ \sup_{0\le t\le T}E_u(t;d)=\infty$.
\item $\displaystyle\sup_{d\in D_s(Z)}\ \sup_{0\le t\le T}E_u(t;d)\ge c\,s^{-17/36}$ for $s\ge s_0(T)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) For every fixed $L$ we have $Ls^{-1/2}\le T$ for $s$ large and $D_s(0)\subset D_s(Z)$, so by Theorem~\ref{thm:short}(b) the lower limit is at least $|g|^{3/2}V^{1/4}H_*^{7/4}\hat v((g^2H_*/V)^{1/4}L)$; let $L\to\infty$ and use Theorem~\ref{thm:vhat}. (b) Take $L=c_1s^{1/18}$ in Theorem~\ref{thm:breakdown}; then $L^{1/2}s^{-1/2}=c_1^{1/2}s^{-17/36}$ and $Ls^{-1/2}=c_1s^{-4/9}\le T$ for $s$ large.
\end{proof}

Part (a) also follows from (b), but the proof of (a) given above needs neither Section~\ref{sec:lin} nor Section~\ref{sec:proofbeyond}.

Part (a) is not special to the potential $\frac12g^2\phi^2W^2$. By~\cite[Theorem~1.4]{PaperI} the limit in Theorem~\ref{thm:short}(b) is the same, with the same function $\hat v$, for every coupling potential $P(\phi,v-u)$ in the class $(\mathrm H_2)$ of~\cite{PaperI}, for instance $\frac12g^2\phi^2W^2+\frac\lambda4\phi^4$ and $\frac12(m_0+gW)^2\phi^2+\frac\lambda4\phi^4$ with $\lambda\ge0$. With Theorem~\ref{thm:vhat} the proof above gives (a) for all these systems. We do not claim (b) for them: the lower-order terms produce errors of a different size in Section~\ref{sec:proofbeyond}.

\begin{remark}\label{rem:breakdown}
\begin{enumerate}[label=(\roman*)]
\item The large values are attained at times $t\asymp Ls^{-1/2}$, which tend to $0$ as $s\to\infty$. We make no statement on $E_u(T)$ at a prescribed time $T$.
\item The data depend on $s$ and $L$. The packet carried by $\phi$ has width $\asymp L^{1/2}s^{-1/2}$, much larger than its wavelength $\asymp s^{-1/2}$. For families generated by one fixed profile a bound of order $s^{-1/2}$ on $[0,T]$ remains possible.
\item The exponents $\ell^{1/2}$ and $17/36$ are not expected to be optimal. The constants are very small, because the light-speed point of Section~\ref{sec:mathieu} lies very close to the edge of an instability interval; the growth $\ell^{1/2}$ is not visible in numerical experiments such as those of~\cite[Remark~7.4]{PaperI}.
\end{enumerate}
\end{remark}

\subsection{Strategy}
\emph{The mechanism.} In normalised variables the effective system consists of a Klein--Gordon field $\Phi$ with spatially constant, time-dependent mass $X(\tau)^2$, an oscillator $X$ driven by $\norm\Phi_2^2$, and a passive wave $U$ with source $X\Phi^2$. For a constant mass, waves of $\Phi$ travel at speed less than one and cannot stay in phase with $U$. For periodic $X$ the field $\Phi$ is a superposition of Floquet waves with frequency $\nu(p)$, $p=|k|$, and $\nu_p\to\infty$ at the edge of an instability interval; so the group velocity takes the value one on the way to the edge. We show that this can be arranged together with the phase-matching condition $\nu(p)=p+\frac12$ (Section~\ref{sec:mathieu}). A packet of width $\ell^{1/2}$ of such waves radiates coherently up to time $\ell$ and transfers an energy $\gtrsim\ell^{1/2}$ to $U$ (Section~\ref{sec:refsol}); this proves Theorem~\ref{thm:vhat}.

\emph{Long windows.} To reach windows growing like a power of $s$ we need a solution of the full system that follows the reference solution up to time $\ell$. There are two obstacles. First, the linearisation couples the packet to the oscillator $X$. We show that it grows only polynomially (Section~\ref{sec:lin}): the possible growth comes from the resolvent near $\omega=0$, where time translation produces a zero mode; a symmetry shows that no further singularity splits off from it, so that the pole has order at most two. Second, frequencies in the instability intervals grow exponentially. There are finitely many of them, and we remove them by a shooting argument (Section~\ref{sec:proofbeyond}).

\subsection{Related work}
As $s\to\infty$, \eqref{eq:system} is a fast singular limit of a hyperbolic system with data that are not well prepared~\cite{KlainermanMajda,Schochet94,Grenier}. For Zakharov-type systems~\cite{SchochetWeinstein,MN08}, regular limit systems are valid on time scales of order one~\cite{BSSZ}, and on tori the spatial mean of the fast field changes the limit~\cite{DSS}. We consider longer times and the worst case over a data class. The mean of the fast field oscillates and drives a parametric resonance in $\phi$, as in preheating theory~\cite{KLS,BTW}. There the instability intervals are the source of growth. Here their edges provide the light-speed waves, while their interiors are an obstacle.

The Floquet theory we use is classical~\cite{MagnusWinkler}. Hill's equation also enters the study of the energy of linear wave equations with time-periodic coefficients, for instance in~\cite{WirthPeriodic,GirardiWirth}. Time-periodic potentials with compact support can produce exponential growth for the linear wave equation~\cite{CPR}, while a defocusing nonlinearity keeps the growth at most polynomial~\cite{PetkovTzvetkov}; there the potential is prescribed, whereas here the oscillation is part of the solution and draws on the conserved energy. Resonant transfer from an oscillating mode to radiation is studied in~\cite{SofferWeinstein}, for small solutions of a scalar equation with a potential and for large times; here the energy is of order one, the times are short, and the energy passes to another field. Phase matching between a Floquet mode and its second harmonic is studied, formally and numerically, for photonic time crystals in~\cite{Konforty}, where both waves propagate in the same modulated medium. Here the second harmonic is radiated into a field that is not modulated, and a packet stays in phase with it because its group velocity is one. We are not aware of earlier work in which Floquet waves that travel at the speed of a second field are used to transfer energy to that field.

\section{Scaling and the reference system}\label{sec:breakdown}

Theorem~\ref{thm:vhat} is proved in Sections~\ref{sec:mathieu} and~\ref{sec:refsol}, Theorem~\ref{thm:breakdown} in Sections~\ref{sec:lin} and~\ref{sec:proofbeyond}. From~\cite{PaperI} we use only Theorem~\ref{thm:short}, and the well-posedness of \eqref{eq:system}~\cite[Section~2]{PaperI}.

\emph{Notation.} In Sections~\ref{sec:breakdown}--\ref{sec:proofbeyond} the symbols $r$, $N$, $\mu$ and $\zeta$ have meanings unrelated to those in~\cite{PaperI}; $Q_0$ denotes the $\pi$-periodic function $\norm{\Phi_0(t)}_2^2$.

\subsection{Scaling}

Let $A\in(0,1]$ be a parameter that will be fixed in terms of $H_*$, and put
\begin{equation}\label{eq:scal}
r=(2\pi)^{3/4}A^{-1/2}s^{-1/2},\qquad \iota=A^2r,\qquad x=ry,\quad t=r\tau,
\end{equation}
\[
u=\tfrac{A^2}gU,\qquad v=\tfrac1{gr}(X+{\mathsf v^\circ}),\qquad \phi=\tfrac A{g\,r^{1/2}}\Phi,\qquad y\in\T_r:=(\R/2\pi r^{-1}\Z)^3 ,
\]
where $X=X(\tau)$ is the spatial mean of $grv$. With $Y={\mathsf v^\circ}-\iota U$, system \eqref{eq:system} becomes
\begin{equation}\label{eq:sc}
\begin{gathered}
U_{\tau\tau}-\Delta U=\Phi^2(X+Y),\qquad s^{-2}{\mathsf v^\circ}_{\tau\tau}-\Delta{\mathsf v^\circ}=-\iota\big(\Phi^2(X+Y)\big)^\circ,\\
\Phi_{\tau\tau}-\Delta\Phi+r^2m^2\Phi=-(X+Y)^2\Phi,\qquad X''=-\int_{\T_r}\Phi^2(X+Y)\,dy,
\end{gathered}
\end{equation}
where $f^\circ$ denotes $f$ minus its mean; the coefficient in the last equation is $s^2A^2r^4/(2\pi)^3=1$. Writing $E_U=\frac12\int(U_\tau^2+|\nabla U|^2)$, we have
\begin{equation}\label{eq:Escal}
E_u(r\tau)=g^{-2}A^4\,r\,E_U(\tau).
\end{equation}
If $U(0)=U_\tau(0)=0$ and ${\mathsf v^\circ}(0)={\mathsf v^\circ}_\tau(0)=0$, then
\begin{equation}\label{eq:Hscal}
H=\frac{A^2}{2g^2}\Big(\norm{\Phi_\tau}_2^2+\norm{\nabla\Phi}_2^2+r^2m^2\norm{\Phi}_2^2+X'^2+X^2\norm{\Phi}_2^2\Big)\Big|_{\tau=0},\qquad \norm{\phi(0)}_2=\frac{A\,r}{|g|}\norm{\Phi(0)}_2 .
\end{equation}
From now on $\tau$ is written $t$. Functions on $\T_r$ are expanded as $\Phi=(2\pi)^{-3/2}r^3\sum_{k\in r\Z^3}\hat\Phi(k)e^{ik\cdot y}$, so that $\norm{\Phi}_2^2=r^3\sum|\hat\Phi(k)|^2$. For $r\le1$ the embeddings $\norm f_q\le C\norm f_{H^1}$ ($2\le q\le6$) and $\norm{f^\circ}_6\le C\norm{\nabla f}_2$ hold with $C$ independent of $r$.

\subsection{The reference system}

Dropping $Y$ and $r^2m^2$ in \eqref{eq:sc} leaves the \emph{reference system}
\begin{equation}\label{eq:ref}
\Phi_{tt}-\Delta\Phi+X^2\Phi=0,\qquad X''+\norm{\Phi}_2^2X=0,
\end{equation}
in which $U$ is a passive wave with source $X\Phi^2$. This is the normalised effective system \eqref{eq:ESn} with $\hat b=X$, posed on $\T_r$ or on $\R^3$. By \eqref{eq:Escal}, a solution with $E_U(\ell)\gtrsim\ell^{1/2}$ gives $E_u\gtrsim s^{-1/2}\ell^{1/2}$.

\section{A light-speed point at the edge of an instability interval}\label{sec:mathieu}

We look for a wave number $p$ at which a packet of $\Phi$ drives $U$ resonantly when $X=a\cos t$. If $\Phi$ has frequency $\nu(p)$, then $\Phi^2$ has frequency $2\nu(p)$ and wave number $2p$, and the factor $X$ shifts the frequency by $\pm1$. A wave of $U$ with wave number $2p$ has frequency $2p$. So the source is in resonance if $2\nu(p)-1=2p$, and the whole packet stays in resonance if in addition it travels at speed one:
\[
\nu(p)=p+\tfrac12,\qquad\nu_p(p)=1 .
\]
These are two equations for the two unknowns $p$ and $a$. For each integer $n\ge2$ the first defines a curve $a=a(p)$, $n-\frac12<p<n+\frac12$, along which $\nu_p\to\infty$ as $p\downarrow n-\frac12$, where the curve reaches an instability interval (Lemma~\ref{lem:gamma}). For $n$ large, $\nu_p<1$ at $p=n$ (Lemma~\ref{lem:slow}); so $\nu_p=1$ somewhere in between, and there the resonant part of the source does not vanish (Lemma~\ref{lem:match}).

\subsection{Floquet solutions}

Let $\mathcal X$ be the space of continuous real even functions $X$ with $X(t+\pi)=-X(t)$, with the supremum norm. For $X\in\mathcal X$ and $p>0$ consider
\begin{equation}\label{eq:hill}
f''+(p^2+X^2)f=0 ,
\end{equation}
whose potential is even and $\pi$-periodic. Let $\Delta$ be the trace of the transfer matrix over $[0,\pi]$ and $\nu\ge0$ the rotation number; where $|\Delta|\le2$ we have $\Delta=2\cos\pi\nu$, while inside an instability interval $|\Delta|>2$ and $\nu$ is an integer. Then $\nu$ is continuous in $(p,X)$ and $|\Delta|<2$ if and only if $\nu\notin\Z$. In that case there is a unique solution $f_p$ with
\begin{equation}\label{eq:fnorm}
f_p(t+\pi)=e^{-i\pi\nu}f_p(t),\qquad -\operatorname{Im}(\bar f_pf_p')=1,\qquad f_p(0)>0 .
\end{equation}
Indeed the second condition gives $f_p\ne0$ and $(\arg f_p)'=-|f_p|^{-2}$, so the phase decreases at mean rate $\nu=\langle|f_p|^{-2}\rangle$, where $\langle\cdot\rangle$ is the average over $[0,\pi]$. We use the following standard facts, valid where $|\Delta|<2$ (for the Floquet theory see \cite[\S1.3]{MagnusWinkler}; short proofs are given below).
\begin{enumerate}[label=(F\arabic*)]
\item If $\mathsf y(\cdot;t)$ solves \eqref{eq:hill} with $\mathsf y(t;t)=0$, $\partial_\sigma\mathsf y(t;t)=1$, then $|f_p(t)|^2=\mathsf y(t+\pi;t)/\sin\pi\nu$. Hence $|f_p|^2$ and $\nu$ are locally analytic in $(p,X)\in\R\times\mathcal X$. Since the potential is even, $\overline{f_p(-t)}=f_p(t)$; so $|f_p|^2$ is even and $\pi$-periodic, $f_p'(0)=-i/f_p(0)$, and $f_p$ itself is locally analytic in $(p,X)$.
\item Under a $\pi$-periodic perturbation $w$ of the potential, $\delta\nu=\frac12\langle w|f_p|^2\rangle$. In particular $\nu_p=p\langle|f_p|^2\rangle>0$.
\end{enumerate}
For (F1), let $\mathsf M_t$ be the transfer matrix from $t$ to $t+\pi$; it is diagonal in the basis $(f_p,f_p')$, $(\bar f_p,\bar f_p')$ with eigenvalues $e^{\mp i\pi\nu}$, and the Wronskian of $f_p,\bar f_p$ is $2i$, so its $(1,2)$ entry $\mathsf y(t+\pi;t)$ is $|f_p(t)|^2\sin\pi\nu$. For (F2) use $\delta\Delta=-\int_0^\pi w(\sigma)(\mathsf M_\sigma)_{12}\,d\sigma$.

\subsection{The Mathieu case}

In this subsection $X=a\cos t$ with $a>0$, $S=a^2/2$, so that the potential is $\Upsilon =S(1+\cos2t)$, and $\nu=\nu(p,a)$.

\begin{lemma}\label{lem:open}
If $p,a>0$ and $\nu(p,a)=n\ge1$ is an integer, then the transfer matrix over $[0,\pi]$ is not $\pm I$. If moreover $\Delta=\pm2$ there, then $\Delta_p\ne0$.
\end{lemma}
\begin{proof}
By continuity $\Delta$ has the sign of $(-1)^n$ on $\{\nu=n\}$, so for the first claim it suffices to exclude the matrix $(-1)^nI$. This is Ince's theorem that Mathieu's equation has no coexisting periodic solutions. Indeed, otherwise every solution would have the form $\sum_kc_ke^{i(n+2k)t}$ with rapidly decreasing coefficients satisfying $(p^2+S-(n+2k)^2)c_k+\frac S2(c_{k+1}+c_{k-1})=0$. For two solutions the Casoratian $c_kd_{k+1}-c_{k+1}d_k$ is independent of $k$ and tends to $0$, so it vanishes and the solutions are proportional, a contradiction.

For the second claim, $\partial_{p^2}\Delta=-\int_0^\pi(\mathsf M_\sigma)_{12}\,d\sigma$ as in (F2). The entry $(\mathsf M_\sigma)_{12}$ is a quadratic form in the two fundamental solutions at $\sigma$, with discriminant $\Delta^2-4=0$. So it is, up to sign, the square of a solution, which is nontrivial because the transfer matrix is not $\pm I$. Hence the integral does not vanish.
\end{proof}

Let $q=(p^2+\Upsilon )^{1/2}$ and $\zeta=q'/(2q)=\Upsilon '/(4q^2)$. For a real solution write $f=\rho\sin\vartheta$, $f'=q\rho\cos\vartheta$; then $\vartheta'=q+\zeta\sin2\vartheta$. From $|\Upsilon '|\le2a\sqrt \Upsilon $ and $\sqrt \Upsilon /q^2\le1/(2p)$ we get $|\zeta|\le a/(4p)$, hence
\begin{equation}\label{eq:wkb0}
|\nu-\langle q\rangle|\le\frac a{4p},\qquad \langle q\rangle-p=\Big\langle\frac \Upsilon {q+p}\Big\rangle\ge\frac{a^2}{2(2p+a)} .
\end{equation}
In particular $\nu(p,a)\to\infty$ as $a\to\infty$, locally uniformly in $p\in(\frac12,\infty)$.

\begin{lemma}\label{lem:gamma}
Let $n\ge2$ and $p_n=n-\frac12$. For each $p\in(p_n,p_n+1)$ there is a unique $a(p)>0$ with $\nu(p,a(p))=p+\frac12$, and $a(\cdot)$ is real-analytic. As $p\downarrow p_n$, $\nu_p(p,a(p))\to+\infty$.
\end{lemma}
\begin{proof}
\emph{The curve.} We have $\nu(p,0)=p$, and $\nu$ is continuous, tends to $\infty$ as $a\to\infty$ and is nondecreasing in $a$ by Sturm comparison. Where $\nu\notin\Z$, it is analytic and (F2) gives $\nu_a=a\langle\cos^2t\,|f_p|^2\rangle>0$. Since $p+\frac12\in(n,n+1)$, existence, uniqueness and analyticity of $a(p)$ follow, the last by the implicit function theorem.

\emph{The endpoint.} We use $\nu_p=-\Delta_p/(2\pi\sin\pi\nu)$. On the curve $\nu_p>0$, and $\sin\pi\nu\to0$ as $p\downarrow p_n$, so it suffices that $\Delta_p$ stays away from $0$. Now $a(p)$ stays bounded, and any limit point $a_*$ satisfies $\nu(p_n,a_*)=n$; as $\nu(p_n,0)=p_n\ne n$, $a_*>0$. Along the curve $|\Delta|<2$, so $|\Delta(p_n,a_*)|\le2$, and with $\nu(p_n,a_*)=n$ this gives $\Delta(p_n,a_*)=2(-1)^n$. By Lemma~\ref{lem:open}, $\Delta_p(p_n,a_*)\ne0$. Since this holds for every limit point, $|\Delta_p|$ is bounded below near the endpoint.
\end{proof}

On the curve $\nu=p+\frac12$, \eqref{eq:wkb0} gives $\frac{a^2}{2(2p+a)}\le\frac12+\frac a{4p}$. For $p$ large this excludes $a\ge p$ and then yields $a^2\le Cp$. Since $|\Upsilon'|\le a^2$, $|\Upsilon''|\le2a^2$ and $q\ge p$, on the curve we also have $|\zeta|\le a^2/(4p^2)\le C/p$ and $|\zeta'|\le Ca^2/p^2\le C/p$, and the first bound in \eqref{eq:wkb0} improves to $|\nu-\langle q\rangle|\le\sup|\zeta|\le C/p$. Consequently, with constants independent of $p$,
\begin{equation}\label{eq:sizes}
0\le \Upsilon \le Cp,\quad|\zeta|+|\zeta'|\le\frac Cp,\quad q=p+\frac \Upsilon {2p}+O\big(\tfrac1p\big),\quad\frac Sp=1+O\big(\tfrac1p\big);
\end{equation}
the last relation comes from $\frac12=\nu-p=\frac S{2p}+O(\frac1p)$. With $\varphi(t)=\int_0^tq$, write $f=f_p$ as
\[
f=q^{-1/2}(\alpha e^{-i\varphi}+\beta e^{i\varphi}),\qquad f'=-iq^{1/2}(\alpha e^{-i\varphi}-\beta e^{i\varphi}).
\]
Then, with $N=|\alpha|^2+|\beta|^2$,
\begin{equation}\label{eq:ab}
\alpha'=\zeta\beta e^{2i\varphi},\quad\beta'=\zeta\alpha e^{-2i\varphi},\quad|\alpha|^2-|\beta|^2=1,\quad|f|^2=q^{-1}\big(N+2\operatorname{Re}\alpha\bar\beta e^{-2i\varphi}\big).
\end{equation}
Since $|N'|\le2|\zeta|N$, $N=N(0)(1+O(\frac1p))$ on a period. For $h=q^{-1}\alpha\bar\beta$, integration by parts gives
\begin{equation}\label{eq:crossterm}
\big|\langle he^{-2i\varphi}\rangle\big|\le\frac Cp\big(\sup|h|+\sup|h'|\big).
\end{equation}

\begin{lemma}[Group velocity below one]\label{lem:slow}
For $n$ large, $\nu_p(n,a(n))\le1-\frac1{2n}+\frac C{n^2}<1$.
\end{lemma}
\begin{proof}
At $p=n$ we have $\nu=n+\frac12$, the middle of the range $(n,n+1)$. We show that the reflected wave $\beta$ is therefore small, so that the leading term of $\nu_p-1$ comes from the mean of the potential. Comparing coefficients in $f(\pi)=e^{-i\pi\nu}f(0)$, with $q(\pi)=q(0)$,
\[
\alpha(\pi)e^{-i\varphi(\pi)}=e^{-i\pi\nu}\alpha(0),\qquad\beta(\pi)e^{i\varphi(\pi)}=e^{-i\pi\nu}\beta(0).
\]
By \eqref{eq:ab}, $\alpha$ and $\beta$ vary by $O(\sqrt N/p)$ on a period. As $|\alpha|^2\ge N/2$, the first identity gives $e^{i\varphi(\pi)}=e^{i\pi\nu}+O(\frac1p)$, and the second then gives $\beta(0)(e^{i\pi\nu}-e^{-i\pi\nu})=O(\sqrt N/p)$. Since $|2\sin\pi\nu|=2$, $\beta=O(\sqrt N/p)$ and $N=1+O(p^{-2})$. In \eqref{eq:crossterm}, $|h|+|h'|\le Cp^{-2}$, so the cross term averages to $O(p^{-3})$. By (F2) and \eqref{eq:sizes},
\[
\nu_p=p\langle|f|^2\rangle=p\langle q^{-1}\rangle+O(p^{-2})=1-\frac S{2p^2}+O(p^{-2})=1-\frac1{2p}+O(p^{-2}).\qedhere
\]
\end{proof}

\begin{lemma}[Matching coefficient]\label{lem:match}
For $n$ large the following holds. If $p\in(p_n,n]$, $a=a(p)$ and $\nu_p(p,a)=1$, then
\[
\mathsf c:=\big\langle Xf_p^2e^{2ipt}\big\rangle\ne0 .
\]
\end{lemma}
\begin{proof}
At a light-speed point the wave is almost a pure WKB wave, so $\mathsf c$ can be computed. By (F2) and $\nu_p=1$ we have $\langle|f|^2\rangle=1/p$, while \eqref{eq:ab} and \eqref{eq:crossterm} give $\langle|f|^2\rangle\ge\frac{N(0)}p(1-\frac Cp)$. Hence $N\le1+\frac Cp$, that is,
\[
|\beta|^2=\tfrac12(N-1)\le\frac Cp,\qquad\alpha(t)=\alpha(0)+O(p^{-3/2}),\qquad|\alpha(0)|\ge1 .
\]
So $f=p^{-1/2}\alpha(0)e^{-i\varphi}+O(p^{-1})$. The phase is, by \eqref{eq:sizes} and $S/p=1+O(\frac1p)$,
\[
\varphi(t)-pt=\frac1{2p}\int_0^t\Upsilon+O\big(\tfrac1p\big)=\frac S{2p}\Big(t+\tfrac12\sin2t\Big)+O\big(\tfrac1p\big)=\tfrac t2+\tfrac14\sin2t+O\big(\tfrac1p\big).
\]
With $X=a\cos t$ we get, uniformly on $[0,\pi]$,
\[
Xf^2e^{2ipt}=\frac ap\Big[\alpha(0)^2\cos t\;e^{-it-\frac i2\sin2t}+O(p^{-1/2})\Big].
\]
Now $\cos t\,e^{-it}=\frac12(1+e^{-2it})$ and $e^{-\frac i2\sin\theta}=\sum_kJ_k(\frac12)e^{-ik\theta}$, so the mean of the leading term is given by two Bessel functions:
\[
\big\langle\cos t\;e^{-it-\frac i2\sin2t}\big\rangle=\tfrac12\big(J_0(\tfrac12)+J_{-1}(\tfrac12)\big)=\tfrac12\big(J_0(\tfrac12)-J_1(\tfrac12)\big)\ge\tfrac12\big(\tfrac{15}{16}-\tfrac14\big)>0 .\qedhere
\]
\end{proof}

\subsection{The case \texorpdfstring{$n=2$}{n=2}}

Lemmas~\ref{lem:slow} and~\ref{lem:match} are asymptotic in $n$, and they suffice for all results of this paper. For $n=2$ their conclusions can be checked by a short computation with rigorous error bounds. This gives an explicit light-speed point.

\begin{proposition}[Computer-assisted]\label{prop:n2}
Let $n=2$ and let $a(\cdot)$ be the curve of Lemma~\ref{lem:gamma}. Then
\begin{enumerate}[label=(\roman*)]
\item $\nu_p(p,a(p))>1$ for $p=1.57$ and $p=1.5773$, and $\nu_p(p,a(p))<1$ for $p=1.5774$ and $p=1.59$; in particular $\nu_p(p,a(p))=1$ for some $p\in(1.5773,1.5774)$;
\item $|\langle Xf_p^2e^{2ipt}\rangle|\ge0.19$ for all $p\in[1.57,1.59]$ and $a=a(p)$.
\end{enumerate}
\end{proposition}
\begin{proof}
All quantities are enclosed in ball arithmetic with the library Arb~\cite{Arb}, called through \texttt{python-flint}; the programs are ancillary files. The fundamental solutions of \eqref{eq:hill} and their $p$-derivatives are computed on $32$ steps of length $\pi/32$ by Taylor series of degree $26$. The remainders are bounded by a geometric majorant: the $k$-th Taylor coefficient of the potential $p^2+a^2\cos^2t$ at any point is a number $V_k$ with $|V_k|\le P2^k/k!$, $P=p^2+a^2$. Let $y_k,z_k$ be the Taylor coefficients of a solution and of its $p$-derivative, so that $(k+1)(k+2)y_{k+2}=-\sum_jV_jy_{k-j}$ and $(k+1)(k+2)z_{k+2}=-\sum_jV_jz_{k-j}-2py_k$. If $|y_j|,|z_j|\le C_02^j$ for $j\le k$ and $Pe+2p\le4(k+1)(k+2)$, then the same bound holds for $j=k+2$. The condition holds for all $k\ge25$, since its left side is below $22$, and $C_0$ is taken as the maximum of $2^{-j}|y_j|$ and $2^{-j}|z_j|$ over the computed coefficients $j\le26$.

\emph{Enclosing $a(p)$.} For the values of $(p,a)$ used, \eqref{eq:wkb0} and $p\le\langle q\rangle\le(p^2+a^2/2)^{1/2}$ give $1<\nu<3$. In this range $\Delta>2\cos\pi(p+\frac12)$ implies $\nu<p+\frac12$. By (F1), $\sin\pi\nu$ has the sign of the $(1,2)$ entry $\mathsf M_{12}$ of the transfer matrix over $[0,\pi]$; so $|\Delta|<2$, $\mathsf M_{12}>0$ and $\Delta<2\cos\pi(p+\frac12)$ imply $\nu\in(2,3)$ and $\nu>p+\frac12$. Checking the first condition at $a_-$ and the others at $a_+$ gives $a_-<a(p)<a_+$. For an interval of values of $p$ the difference $\Delta-2\cos\pi(p+\frac12)$ is enclosed by the mean value theorem in $p$.

(i) follows from $\nu_p=-\Delta_p/(2\pi\sin\pi\nu)$ and enclosures of $a(p)$ of radius about $10^{-9}$. (ii) The interval $[1.57,1.59]$ is divided into $1000$ parts, and on each of them $a(p)$ is enclosed as above in an interval of radius at most $8\cdot10^{-5}$. There $f_p=f_p(0)\varphi_1-if_p(0)^{-1}\varphi_2$ with $f_p(0)^2=\mathsf M_{12}/\sin\pi\nu$ and $\sin\pi\nu=\cos\pi p$ on the curve, and the average is enclosed by evaluating the integrand on $640$ subintervals of $[0,\pi]$. The smallest lower bound obtained is $0.196$.
\end{proof}

\subsection{Choice of \texorpdfstring{$n$}{n} and of the frequency set}\label{ssec:choice}

Put $G_1=\nu-p-\frac12$ and $G_2=\nu_p-1$. Later $X$ is only close to $a\cos t$. To keep a common zero of $G_1$ and $G_2$ under this perturbation, we fix a region in the $(p,a)$-plane such that $G_1$ changes sign between one pair of opposite sides and $G_2$ between the other. Fix $n$ and an interval $[p_-,p_+]\subset(p_n,n]$ such that $G_2(p_-,a(p_-))>0>G_2(p_+,a(p_+))$ and $\mathsf c\ne0$ at every zero of $G_2(p,a(p))$ in $[p_-,p_+]$. There are two ways to do this, and what follows applies to both. Either take $n$ so large that Lemmas~\ref{lem:slow} and~\ref{lem:match} hold, $p_+=n$, and $p_-\in(p_n,n)$ given by Lemma~\ref{lem:gamma}; this uses no computation. Or take $n=2$ and $[p_-,p_+]=[1.57,1.59]$, by Proposition~\ref{prop:n2}; the interval $[1.5773,1.5774]$ is also possible and then contains the $p_0$ of Proposition~\ref{prop:ref}. For a small $\omega_0>0$ let
\[
\mathcal P=\{(p,a):p_-\le p\le p_+,\ |a-a(p)|\le\omega_0\},
\]
with $\omega_0$ chosen so that on $\mathcal P$ we have $\nu\notin\Z$ and $a>0$; $\pm G_1>0$ on $a=a(p)\pm\omega_0$; $G_2>0$ on $p=p_-$ and $G_2<0$ on $p=p_+$. By compactness and the choice of $n$ and $[p_-,p_+]$ there are $\omega_1,c_{\mathsf m}>0$ such that
\begin{equation}\label{eq:robust}
(p,a)\in\mathcal P,\quad|G_1|+|G_2|\le\omega_1\quad\Longrightarrow\quad|\mathsf c|\ge2c_{\mathsf m} .
\end{equation}
Along the curve $a=a(p)$ the function $\nu_p-1$ is real-analytic and not identically zero, so it has finitely many zeros in $[p_-,p_+]$, none of them at an endpoint. At each zero $p$ we have $2p+1-2n\in(0,1)$. Fix $\sigma\in(0,\frac12)$ such that $2\sigma$ differs from these finitely many numbers. The set $\mathcal P$ is a compact subset of the open set $\{(p,X)\in\R\times\mathcal X:\nu(p;X)\notin\Z\}$ (identifying $(p,a)$ with $(p,a\cos t)$), on which the quantities in (F1), $\nu_p$ and $\mathsf c$ are continuous. Hence there are $\delta_1>0$, $\omega_0'>\omega_0$ and $\kappa>0$ such that on
\[
\mathcal P'=\{(\rho,a\cos t+Y):\ p_--\delta_1\le\rho\le p_++\delta_1,\ |a-a(\rho)|\le\omega_0',\ \norm Y_\infty\le\kappa\}
\]
we have $\nu\notin\Z$ and these quantities are uniformly bounded and uniformly Lipschitz. Below we take $\delta\le\delta_1$ with $C\delta\le\omega_0'-\omega_0$ and $\gamma$ so small that $C\gamma\le\kappa$; then every pair $(|k|,X)$ with $k$ in the support of the packet and $X$ as in Proposition~\ref{prop:ref} lies in $\mathcal P'$. From here on constants may depend on $n$, $\mathcal P$ and $\sigma$.

\section{Reference solutions}\label{sec:refsol}

The second equation in \eqref{eq:ref} is satisfied by adding to the packet a \emph{background} at high frequency $\rho_0$, whose $L^2$ norm is almost constant in time. Let $\rho_0=N_0+\sigma$ with $N_0$ a large integer, let $\varepsilon\in(0,1]$ and put
\[
\gamma=\rho_0^{-1}+\varepsilon^2 .
\]

\begin{proposition}[Reference solutions]\label{prop:ref}
There are $\gamma_0>0$ and, for every choice of $\varepsilon,\rho_0$ with $\gamma\le\gamma_0$, constants $d_0,c_0,\ell_0,C>0$ with the following property. For all $\ell\ge\ell_0$ and $0<r\le\ell^{-2}$, with $\delta=d_0\ell^{-1/2}$, there is a smooth real solution $(\Phi_0,X_0)$ of \eqref{eq:ref} on $\T_r$ such that $X_0\in\mathcal X$, $\hat\Phi_0$ is supported in $\Sigma=\Sigma_p\cup\Sigma_b$, the $\delta$-neighbourhoods of $\pm p_0e_3$ and $\pm\rho_0e_1$ for some $p_0\in[p_-,p_+]$, and, with $f_\rho,\nu$ the Floquet solutions and rotation number for $X_0$:
\begin{enumerate}[label=(\alph*)]
\item for each $k\in\Sigma$, $\hat\Phi_0(k,\cdot)$ is a multiple of $f_{|k|}$ or of $\bar f_{|k|}$; moreover $\norm{\Phi_0}_{H^1}+\norm{\Phi_{0,t}}_{H^1}+|X_0|+|X_0'|\le C$, and the $\pi$-periodic function $Q_0(t):=\norm{\Phi_0(t)}_2^2$ satisfies $|Q_0-1|\le C'\gamma$, where $C'$ and the bound for $|X_0|$ do not depend on $\varepsilon,\rho_0$;
\item $\nu(p_0)=p_0+\frac12$, $\nu_p(p_0)=1$, and $p_0$ tends to the finite zero set of \S\ref{ssec:choice} as $\gamma\to0$;
\item for every $t_0\in[-\pi,0]$, $\big\|\int_{t_0}^{t_0+\ell}e^{-it|D|}X_0\Phi_0^2\,dt\big\|_2^2\ge c_0\ell^{1/2}$.
\end{enumerate}
The constants do not depend on $\ell$ or $r$. The same holds on $\R^3$ in place of $\T_r$, with $r^3\sum_{k\in r\Z^3}$ replaced by $\int_{\R^3}dk$ throughout.
\end{proposition}

\begin{proof}
\emph{Ansatz.} Let $\chi\in C_c^\infty(\R^3)$ be nonnegative, radial, supported in the unit ball, and put $\chi_\delta^{e}(\xi)=\mathsf n\,\delta^{-3/2}\chi((\xi-e)/\delta)$, where $\mathsf n$ is chosen so that $r^3\sum_{k\in r\Z^3}|\chi_\delta^e(k)|^2=1$. Since $r/\delta=O(\ell^{-3/2})$, $\mathsf n$ is bounded above and below and depends continuously on $e$. For $(p_0,a)\in\mathcal P$, $\mu>0$ and $X\in\mathcal X$ let
\begin{equation}\label{eq:ansatz}
\begin{aligned}
\hat\Phi(t,k)={}&\varepsilon\big[\chi_\delta^{p_0e_3}(k)f_{|k|}(t)+\chi_\delta^{p_0e_3}(-k)\overline{f_{|k|}(t)}\big]\\
&+(\mu/2)^{1/2}|k|^{1/2}\big[\chi_\delta^{\rho_0e_1}(k)f_{|k|}(t)+\chi_\delta^{\rho_0e_1}(-k)\overline{f_{|k|}(t)}\big].
\end{aligned}
\end{equation}
Then $\Phi$ is real and solves the first equation of \eqref{eq:ref}. The four terms have disjoint supports, so $\norm{\Phi}_2^2=\mu B[X]+\varepsilon^2P[X]$ with
\[
B[X]=r^3\sum_k|\chi_\delta^{\rho_0e_1}(k)|^2|k|\,|f_{|k|}|^2,\qquad P[X]=2r^3\sum_k|\chi_\delta^{p_0e_3}(k)|^2|f_{|k|}|^2 ;
\]
both are even and $\pi$-periodic by (F1).

\emph{The background is almost constant.} We claim that for every fixed $K_0$, on $\{\norm X_\infty\le K_0\}$, for $\delta$ small and $\rho_0$ large, $\norm{B[X]-1}_\infty\le C/\rho_0$ and $B$ has Lipschitz constant $\le C/\rho_0$. Let $|\rho-\rho_0|\le\delta$. Regarding $X^2$ as a bounded complex perturbation, the Volterra series gives, uniformly in $t$, $\Delta(\rho)=2\cos\pi\rho+O(1/\rho)$ and $\mathsf y(t+\pi;t)=\rho^{-1}\sin\pi\rho+O(\rho^{-2})$, where $|\sin\pi\rho|\ge\frac12\sin\pi\sigma$ for $\delta$ small. So $\nu(\rho)\notin\Z$. For real $X$, writing a real solution as $f=R\sin\vartheta$, $f'=\rho R\cos\vartheta$ gives $\vartheta'=\rho+\rho^{-1}X^2\sin^2\vartheta$, hence $|\nu-\rho|\le K_0^2/\rho$. So $\sin\pi\nu$ has the sign of $\sin\pi\rho$, and (F1) gives $\rho|f_\rho|^2=1+O(1/\rho)$, which is the first bound. For complex $X$ with $\norm X_\infty\le K_0+1$ the same bound holds for the analytic continuation $\mathsf y(t+\pi;t)/\sin\pi\nu$ of $|f_\rho|^2$, and Cauchy estimates give the Lipschitz bound.

\emph{Solving the oscillator equation.} For $\mu$ near $1$, $\norm\Phi_2^2$ is close to $1$, so we look for $X$ close to $a\cos t$ by a contraction argument; the free parameter $\mu$ takes care of the resonant mode $\cos t$. Let $\mathcal X_\perp=\{Y\in\mathcal X:\int_0^{2\pi}Y\cos t\,dt=0\}$, whose elements have only odd frequencies $\ge3$. On $\mathcal X_\perp$ the operator $\mathsf L=(\partial_t^2+1)^{-1}$ is convolution with the absolutely convergent kernel $\frac1\pi\sum_{j\ge3\text{ odd}}\frac{\cos jt}{1-j^2}$, hence bounded; it maps $\mathcal X_\perp$ to itself, since the kernel is even and antiperiodic, and $(\mathsf LY)''=Y-\mathsf LY$. Note that $\Psi_1X\in\mathcal X$, because $\Psi_1$ is even and $\pi$-periodic and $X$ is even and antiperiodic. Write $X=a\cos t+Y$, $\mu=1+\varsigma$ and $\Psi=\mu B[X]+\varepsilon^2P[X]-1=\varsigma+\Psi_1$. The equation $X''=-(1+\Psi)X$ is equivalent to
\[
\varsigma=-\frac1{\pi a}\int_0^{2\pi}\Psi_1X\cos t\,dt,\qquad Y=-\mathsf L\big(\varsigma Y+\Pi_\perp(\Psi_1X)\big),
\]
with $\Pi_\perp$ the projection onto $\mathcal X_\perp$. For $\delta$ and $\norm Y_\infty$ small, the frequencies in $P[X]$ stay in a fixed compact subset of the stability region, so $P$ is bounded and Lipschitz uniformly in $\delta,r$. We use the bounds on $B$ with $K_0=1+\max_{\mathcal P}a$, which does not depend on $\varepsilon,\rho_0$. Thus $\Psi_1$ and its Lipschitz constant in $(\varsigma,Y)$ are $O(\gamma)$, and for $\gamma\le\gamma_0$ the right-hand sides define a contraction on a ball of radius $C\gamma$. The fixed point depends continuously on $(p_0,a)$ and satisfies $|\mu-1|+\norm{X-a\cos t}_\infty\le C\gamma$. A bootstrap in the oscillator equation shows that $X$ is smooth.

\emph{Matching conditions.} By (F1), $\nu(p_0;X)$, $\nu_p(p_0;X)$ and $\mathsf c(p_0;X)$ differ from their Mathieu values by $O(\gamma)$, uniformly on $\mathcal P$ and in $\delta,r$. So for $\gamma$ small the perturbed functions $G_1,G_2$ are continuous on $\mathcal P$ and keep opposite signs on the two pairs of opposite sides. By the Poincar\'e--Miranda theorem (in the coordinates $(p,a-a(p))$) they have a common zero. There the Mathieu values satisfy $|G_1|+|G_2|\le C\gamma\le\omega_1$, so the Mathieu value of $\mathsf c$ satisfies $|\mathsf c|\ge2c_{\mathsf m}$ by \eqref{eq:robust}, and the perturbed value $|\mathsf c|\ge2c_{\mathsf m}-C\gamma\ge c_{\mathsf m}$. This proves (b), and (a) follows from the construction.

\emph{Radiation.} This is where the two matching conditions are used. The quantity in (c) equals $r^3\sum_k\big|\int e^{i|k|t}\hat F(t,k)\,dt\big|^2$ with $F=X_0\Phi_0^2$. Consider $k$ near $2p_0e_3$, $|k-2p_0e_3|\le\delta$. Two points of $\Sigma$ add up to such a $k$ only if both lie near $p_0e_3$, so
\[
\hat F(t,k)=(2\pi)^{-3/2}\varepsilon^2X_0(t)\,r^3\sum_\xi\chi_\delta^{p_0e_3}(\xi)\chi_\delta^{p_0e_3}(k-\xi)f_{|\xi|}(t)f_{|k-\xi|}(t).
\]
We compute the phase of one term. Write $f_\rho=e^{-i\nu(\rho)t}g_\rho$ with $g_\rho$ $\pi$-periodic. The two conditions in (b) say that $\nu(\rho)-\rho$ equals $\frac12$ and is stationary at $p_0$; hence, for $|\rho-p_0|\le C\delta$,
\[
\nu(\rho)=\rho+\tfrac12+O(\delta^2),\qquad g_\rho=g_{p_0}+O(\delta).
\]
Moreover $\xi$ and $k-\xi$ make angles $O(\delta)$ with $e_3$, so $|\xi|+|k-\xi|=|k|+O(\delta^2)$. Together,
\[
|k|-\nu(|\xi|)-\nu(|k-\xi|)=|k|-|\xi|-|k-\xi|-1+O(\delta^2)=-1+O(\delta^2).
\]
The phase differs from that of $e^{-it}$ by $O(\delta^2\ell)=O(d_0^2)$ during the whole time interval; this is why the width $\delta=d_0\ell^{-1/2}$ is the right one. Therefore
\[
e^{i|k|t}X_0f_{|\xi|}f_{|k-\xi|}=X_0e^{-it}g_{p_0}^2+O(d_0^2+\delta)=X_0f_{p_0}^2e^{2ip_0t}+O(d_0^2+\delta).
\]
The main term is $\pi$-periodic with mean $\mathsf c$, so its integral over $[t_0,t_0+\ell]$ is $\mathsf c\,\ell+O(1)$. The weight $r^3\sum_\xi\chi_\delta^{p_0e_3}(\xi)\chi_\delta^{p_0e_3}(k-\xi)$ is a Riemann sum for $\mathsf n^2(\chi*\chi)((k-2p_0e_3)/\delta)$ and is bounded below for $|k-2p_0e_3|\le c\delta$. Choosing $d_0$ small and then $\ell_0$ large,
\[
\Big|\int e^{i|k|t}\hat F(t,k)\,dt\Big|\ge c\,\varepsilon^2\ell\qquad\text{for }|k-2p_0e_3|\le c\delta .
\]
These $k$ fill a volume $c\delta^3$, so the quantity in (c) is at least $c\,\varepsilon^4\ell^2\delta^3=c_0\ell^{1/2}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:vhat}}\label{ssec:vhat}

Fix $\varepsilon,\rho_0$ with $\gamma\le\gamma_0$. For $\ell\ge\ell_0$ take the solution $(\Phi_0,X_0)$ on $\R^3$ of Proposition~\ref{prop:ref} and start it at $t_0=-\frac\pi2$, where $X_0(t_0)=0$. These are admissible data for the normalised effective system \eqref{eq:ESn} with $\hat b(0)=0$, and by (a) their energy $\hh$ is at most a constant $h_1\ge1$ independent of $\ell$. If $\hat U$ has zero data at $t_0$, then $(\hat U_t+i|D|\hat U)(t_0+\ell)$ has $L^2$ norm equal to the square root of the quantity in (c), so $\cE_{\hat U}(t_0+\ell)\ge\frac12c_0\ell^{1/2}$. The scaling of \eqref{eq:ESn} with $\lambda=h_1^{1/4}$ turns this into data with $\hh\le1$, window $\lambda\ell$ and $\cE_{\hat U}\ge\frac12c_0\lambda^{-7}\ell^{1/2}$. Hence $\hat v(\ell')\ge c\,\ell'^{1/2}$ for $\ell'\ge\lambda\ell_0$. For $1\le\ell'\le\lambda\ell_0$ the bound holds with a smaller constant, because $\hat v$ is nondecreasing and $\hat v(\min(1,\ell_0^*))>0$, where $\ell_0^*$ is the constant of Theorem~\ref{thm:short}(c). \qed

\section{Linearisation on the reference frequencies}\label{sec:lin}

Consider, with zero data at the initial time,
\begin{equation}\label{eq:lin}
\psi_{tt}-\Delta\psi+X_0^2\psi=-2X_0x\Phi_0+F,\qquad x''+Q_0x+2X_0\jap{\Phi_0,\psi}=h_0 ,
\end{equation}
where $\hat F$ is supported in $\Sigma$ and $\jap{\cdot,\cdot}$ is the real $L^2$ inner product. We write $0$ for the initial time. It enters only through the lower limit of the integral in \eqref{eq:volt}, and in Step 5 we extend $x$ and $h$ by zero to earlier times and integrate from $-\infty$; so in Steps 2--4 we may choose the origin of time such that $X_0$ is even. Let $\psi_F$ solve $\psi_{tt}-\Delta\psi+X_0^2\psi=F$ with zero data and put $h=h_0-2X_0\jap{\Phi_0,\psi_F}$.

\begin{proposition}[Polynomial growth]\label{prop:lin}
If $\gamma$ is small enough, then, after increasing the constant $\ell_0$ of Proposition~\ref{prop:ref} if necessary, for $\ell\ge\ell_0$ and $0\le t\le\ell$
\[
|x(t)|+|x'(t)|\le C\ell^{3/2}\norm{h}_{L^2(0,t)},\qquad |h|\le|h_0|+C\int_0^t\norm F_2 ,
\]
with $C$ independent of $\ell$, $r$ and the initial time.
\end{proposition}

\begin{proof}
\emph{Step 1: reduction to a Volterra equation for $x$.} The frequencies in $\Sigma$ have positive distance to the instability intervals, so their propagators are uniformly bounded. Hence $\norm{\psi_F}_2\le C\int\norm F_2$, which gives the bound on $h$. The rest $\psi-\psi_F$ is the response to $-2X_0x\Phi_0$. Write $\hat\Phi_0(k)=\alpha_kf_{|k|}$ or $\alpha_k\bar f_{|k|}$. By \eqref{eq:fnorm} the Green function of \eqref{eq:hill} is $\operatorname{Im}(\bar f_\rho(t)f_\rho(t'))$. So the frequency $k$, $\rho=|k|$, contributes to $2X_0\jap{\Phi_0,\psi-\psi_F}$ the term
\[
-4|\alpha_k|^2X_0(t)\int_0^t\operatorname{Re}\big(\bar f_\rho(t)f_\rho(t')\big)\operatorname{Im}\big(\bar f_\rho(t)f_\rho(t')\big)X_0(t')x(t')\,dt' .
\]
Here the product of real and imaginary part is $\frac12\operatorname{Im}\big[(\bar f_\rho(t)f_\rho(t'))^2\big]$. Let $\mathsf m=r^3\sum_k|\alpha_k|^2\delta_{|k|}$, a positive measure in $\rho$. We obtain
\begin{equation}\label{eq:volt}
x''+Q_0x-2\int d\mathsf m(\rho)\int_0^t\operatorname{Im}\big(g_\rho(t)\bar g_\rho(t')\big)x(t')\,dt'=h,\qquad g_\rho=X_0\bar f_\rho^{\,2}.
\end{equation}
Here only $f_\rho^2$ enters, whose frequency $2\nu(\rho)$ is not an even integer; the resonant product $|f_\rho(t)|^2|f_\rho(t')|^2$ cancels. This is why the kernel produces no pole at $\omega=0$. The kernel is small: on the background $|f_\rho|^2\asymp1/\rho$ with weight $\asymp\rho$, and the packet has weight $\asymp\varepsilon^2$, so
\begin{equation}\label{eq:smallkernel}
\int\sup|g_\rho|^2\,d\mathsf m\le C\gamma .
\end{equation}
Here $C$ is independent of $\varepsilon$ and $\rho_0$, and so are all constants up to \eqref{eq:resolvent}; this allows us to take $\gamma$ small below.

\emph{Step 2: Bloch decomposition.} We insert $x=e^{i\omega t}\mathsf p(t)$ with $\mathsf p(t+\pi)=-\mathsf p(t)$ and $\operatorname{Im}\omega<0$, where $\omega$ is taken modulo $2$, and integrate from $-\infty$. Write $g_\rho=e^{2i\nu(\rho)t}p_\rho$ with $p_\rho$ $\pi$-antiperiodic, and $p_{\rho,j}=p_\rho e^{2ijt}$, $\bar p_{\rho,j}=\bar p_\rho e^{2ijt}$ for $j\in\Z$. Let $\langle\cdot|\cdot\rangle$ be the average over $[0,\pi]$. The function $\bar p_\rho\mathsf p$ is $\pi$-periodic with Fourier coefficients $\langle p_{\rho,j}|\mathsf p\rangle$, so
\[
\int_{-\infty}^t\bar g_\rho x\,dt'=\sum_{j\in\Z}\langle p_{\rho,j}|\mathsf p\rangle\,\frac{e^{i(\omega-2\nu(\rho)+2j)t}}{i(\omega-2\nu(\rho)+2j)} ,
\]
and similarly for $\int g_\rho x$, with $-\nu$ in place of $\nu$. Since $-2\operatorname{Im}(g\bar g')=i(g\bar g'-\bar gg')$, \eqref{eq:volt} becomes $\mathsf A(\omega)\mathsf p=\hat h$ with
\begin{equation}\label{eq:Aom}
\mathsf A(\omega)=(\partial_t+i\omega)^2+Q_0+\int d\mathsf m(\rho)\sum_{j\in\Z}\Big[\frac{|p_{\rho,j}\rangle\langle p_{\rho,j}|}{\omega-2\nu(\rho)+2j}-\frac{|\bar p_{\rho,j}\rangle\langle\bar p_{\rho,j}|}{\omega+2\nu(\rho)+2j}\Big].
\end{equation}
For real $\omega$ this is self-adjoint. We compare it with $(\partial_t+i\omega)^2+1$, whose eigenvalues $1-(\omega+j)^2$, $j$ odd, vanish only for $\omega\in2\Z$. By \eqref{eq:smallkernel} and Bessel's inequality the pole terms have norm $\le C\gamma/d$ at distance $d$ from the poles, and $|Q_0-1|\le C\gamma$. So there are only two dangerous regions: the poles and $\omega=0$.

By Proposition~\ref{prop:ref}(b) the poles lie, modulo $2$, within $O(\gamma+\delta)$ of the four points $\pm\omega_p$, $\omega_p=2p_0+1-2n$ (packet), and $\pm2\sigma$ (background). By the choice of $\sigma$ in Section~\ref{ssec:choice} the five points $0,\pm\omega_p,\pm2\sigma$ are distinct modulo $2$, with mutual distances $\ge4d$ for a fixed $d>0$. We take $\gamma$ small compared with $d^3$ and then $\ell_0$ large. We shall prove, for $\operatorname{Im}\omega=-\eta'$, $\eta'\ge1/\ell$,
\begin{equation}\label{eq:resolvent}
\norm{\mathsf A(\omega)^{-1}}_{L^2\to H^2}\le
\begin{cases}
C(1+\gamma/\eta')&\text{within }d\text{ of }\pm\omega_p,\pm2\sigma,\\
C|\omega|^{-2}&\text{for }|\omega|\le d,\\
C&\text{otherwise.}
\end{cases}
\end{equation}
The last case follows by perturbation from $(\partial_t+i\omega)^2+1$.

\emph{Step 3: near a cluster of poles.} Here the size of the perturbation is not small, but its sign helps. Each cluster contains poles of one type only, so near it
\[
\mathsf A(\omega)=\mathsf A_{\rm r}(\omega)+\epsilon\,\mathsf B(\omega-\mathsf\Lambda)^{-1}\mathsf B^*,\qquad\epsilon=\pm1,
\]
where $\mathsf\Lambda$ is multiplication by the real pole positions $\omega_\rho$ on $L^2(d\mathsf m)$ and $\mathsf Bc=\int p_\rho c_\rho\,d\mathsf m$, with the value of $j$ that belongs to the cluster. By \eqref{eq:smallkernel}, $\norm{\mathsf B}\le C\gamma^{1/2}$. The remainder $\mathsf A_{\rm r}$ is holomorphic near the cluster, self-adjoint for real $\omega$, and has a bounded inverse $L^2\to H^2$, by perturbation as before.

Introduce $c=(\omega-\mathsf\Lambda)^{-1}\mathsf B^*\mathsf p$ as a new unknown. Then $\mathsf A\mathsf p=\hat h$ is equivalent to
\[
\mathsf p=\mathsf A_{\rm r}^{-1}(\hat h-\epsilon\mathsf Bc),\qquad\mathsf Nc=\mathsf B^*\mathsf A_{\rm r}^{-1}\hat h,\qquad\mathsf N(\omega)=\omega-\mathsf\Lambda+\epsilon\,\mathsf T(\omega),\quad\mathsf T=\mathsf B^*\mathsf A_{\rm r}^{-1}\mathsf B .
\]
The term $\epsilon\mathsf T$ moves the poles, and the question is whether it moves them off the real axis. It does not, because $\mathsf N(\omega)$ is self-adjoint for real $\omega$ and its derivative is close to the identity. In detail, $\mathsf\Lambda$ is self-adjoint, $\mathsf T(\omega)$ is self-adjoint for real $\omega$, and $\norm{\partial_\omega\mathsf T}\le C\gamma$. So for $\omega=\xi-i\eta'$
\[
\big|\operatorname{Im}\langle\mathsf Nc,c\rangle\big|\ge\eta'\norm c^2-C\gamma\eta'\norm c^2\ge\tfrac12\eta'\norm c^2 ,
\]
and the same holds for $\mathsf N^*$. Hence $\mathsf N$ is invertible with $\norm{\mathsf N^{-1}}\le2/\eta'$. This gives $\norm c\le C\gamma^{1/2}\norm{\hat h}/\eta'$ and $\norm{\mathsf p}_{H^2}\le C(\norm{\hat h}+\gamma^{1/2}\norm c)\le C(1+\gamma/\eta')\norm{\hat h}$, which is the first line of \eqref{eq:resolvent}. The argument uses that $\mathsf m\ge0$, but nothing about the distribution of the poles.

\emph{Step 4: near $\omega=0$.} Here exponential growth could enter. For $|\omega|\le d$ the operator $\mathsf A(\omega)$ is holomorphic. The unperturbed operator $(\partial_t+i\omega)^2+1$ is invertible on the span of $e^{ijt}$, $|j|\ge3$ odd, so by a Schur complement (Lyapunov--Schmidt reduction) $\mathsf A(\omega)$ is invertible if and only if a holomorphic $2\times2$ matrix $\mathsf a(\omega)$ on $\operatorname{span}\{e^{it},e^{-it}\}$ is, and $\norm{\mathsf A^{-1}}\le C(1+\norm{\mathsf a^{-1}})$. Up to $O(\gamma/d)$, $\mathsf a$ is diagonal with entries $1-(\omega\pm1)^2=-\omega(\omega\pm2)$, so
\[
\det\mathsf a(\omega)=\omega^2(\omega^2-4)+O(\gamma/d).
\]
On $|\omega|=d$ the first term has modulus $\ge3d^2$. Since $\gamma\ll d^3$, Rouch\'e's theorem shows that $\det\mathsf a$ has exactly two zeros in $|\omega|<d$. The perturbation could split the double zero of the unperturbed problem into two simple zeros, and if these left the real axis there would be exponential growth. We exclude this in two steps: $0$ is still a zero, and $\det\mathsf a$ is even.

\emph{(a) $\mathsf A(0)X_0'=0$.} This reflects the invariance of \eqref{eq:ref} under translation in time: differentiating the reference solution gives the solution $(\Phi_{0,t},X_0')$ of the linearised equations. We verify it in \eqref{eq:Aom}, where the initial time is $-\infty$. For $\omega=0$ the primitive of $\bar g_\rho X_0'=X_0X_0'f_\rho^2$ in Step 2 is the one with Floquet multiplier $e^{-2\pi i\nu}\neq1$. It is
\[
J_\rho=\tfrac12\big[(\rho^2+X_0^2)f_\rho^2+(f_\rho')^2\big],\qquad J_\rho'=X_0X_0'f_\rho^2,
\]
by \eqref{eq:hill}. With $g_\rho=X_0\bar f_\rho^{\,2}$ and $\operatorname{Im}(\bar f_\rho f_\rho')=-1$,
\[
-2\operatorname{Im}(g_\rho J_\rho)=-X_0\operatorname{Im}\big[(\bar f_\rho f_\rho')^2\big]=2X_0\operatorname{Re}(\bar f_\rho f_\rho')=X_0(|f_\rho|^2)' .
\]
Integration against $d\mathsf m$ gives $X_0Q_0'$. Hence
\[
\mathsf A(0)X_0'=X_0'''+Q_0X_0'+X_0Q_0'=(X_0''+Q_0X_0)'=0 .
\]

\emph{(b) $\det\mathsf a$ is even.} This reflects time reversal. Let $(\mathsf R\mathsf p)(t)=\mathsf p(-t)$. Since $X_0$ is even and $\bar f_\rho(-t)=f_\rho(t)$, we have $p_\rho(-t)=\bar p_\rho(t)$ and $\mathsf Rp_{\rho,j}=\bar p_{\rho,-j}$. So $\mathsf R$ exchanges the two sums in \eqref{eq:Aom}:
\[
\mathsf R\,\frac{|p_{\rho,j}\rangle\langle p_{\rho,j}|}{\omega-2\nu+2j}\,\mathsf R=\frac{|\bar p_{\rho,-j}\rangle\langle\bar p_{\rho,-j}|}{\omega-2\nu+2j}=-\frac{|\bar p_{\rho,-j}\rangle\langle\bar p_{\rho,-j}|}{(-\omega)+2\nu-2j}.
\]
Together with $\mathsf R(\partial_t+i\omega)^2\mathsf R=(\partial_t-i\omega)^2$ this gives $\mathsf R\mathsf A(\omega)\mathsf R=\mathsf A(-\omega)$. As $\mathsf R$ exchanges $e^{it}$ and $e^{-it}$, $\mathsf a(-\omega)$ is $\mathsf a(\omega)$ with rows and columns exchanged, and $\det\mathsf a(-\omega)=\det\mathsf a(\omega)$.

By (a) and (b), $0$ is a zero of $\det\mathsf a$ of even order, hence of order two, and there are no others in the disc. So $\det\mathsf a=\omega^2e(\omega)$ with $e$ zero-free, and the maximum principle for $1/e$ on $|\omega|\le d$ gives $|\det\mathsf a|\ge c|\omega|^2$. This proves the second line of \eqref{eq:resolvent}.

\emph{Step 5: back to the time variable.} By causality we may set $h=0$ outside $[0,t]$. For $\eta>0$ the Floquet--Bloch transform
\[
x(t')=\frac12\int_{-1}^{1}e^{i(\xi-i\eta)t'}\,\mathsf p_\xi(t')\,d\xi,\qquad\mathsf p_\xi\ \pi\text{-antiperiodic},
\]
is, up to a constant, an isometry from $e^{\eta t'}L^2(\R)$ onto $L^2((-1,1);L^2(0,\pi))$. The kernel in \eqref{eq:volt} is bounded and invariant under $(t',t'')\mapsto(t'+\pi,t''+\pi)$, so the solution grows at most exponentially and for large $\eta$ its transform is $\mathsf A(\xi-i\eta)^{-1}\hat h_\xi$, by uniqueness in $e^{\eta t'}L^2$. By \eqref{eq:resolvent}, $\mathsf A(\omega)^{-1}$ is holomorphic and bounded for $\operatorname{Im}\omega\le-1/\ell$, $\hat h$ is entire because $h$ has compact support, and the integrand is $2$-periodic in $\xi$. So the line of integration can be moved to $\eta=1/\ell$ without changing $x$. There $|e^{i(\xi-i\eta)t}|\le e$ for $t\le\ell$, and the Cauchy--Schwarz inequality in $\xi$ and Parseval's identity for $\hat h$ give
\[
|x(t)|+|x'(t)|\le C\Big(\int_{-1}^1\norm{\mathsf A(\xi-i\eta)^{-1}}^2_{L^2\to H^2}\,d\xi\Big)^{1/2}\norm h_{L^2(0,t)} .
\]
By \eqref{eq:resolvent} with $\eta=1/\ell$,
\[
\int_{-1}^{1}\norm{\mathsf A(\xi-i\eta)^{-1}}^2\,d\xi\le C\Big[1+\frac{\gamma^2}{\eta^2}+\int_\R\frac{d\xi}{(\xi^2+\eta^2)^2}\Big]\le C\eta^{-3}=C\ell^3 .
\]
The main contribution comes from the double zero of $\det\mathsf a$ at $\omega=0$.
\end{proof}

From now on $\varepsilon$ and $\rho_0$, hence $\gamma$, are fixed.

\section{Proof of Theorem~\ref{thm:breakdown}}\label{sec:proofbeyond}

\subsection{The remaining frequencies}

For $k\notin\Sigma$ consider $\varphi_k''+(|k|^2+X_0^2)\varphi_k=F_k$ and put $\mathsf s_k=(\jap k\varphi_k,\varphi_k')$ with $\jap k=(1+|k|^2)^{1/2}$. Let $\mathsf M_k\in SL_2(\R)$ be the transfer matrix over the period $\pi$ of $X_0^2$ (a half-period of $X_0$) in these variables. Then $\sup_k\norm{\mathsf M_k}<\infty$: for a solution of the homogeneous equation, $\mathcal E=\jap k^2\varphi_k^2+\varphi_k'^2$ satisfies $|\mathcal E'|=2|\varphi_k\varphi_k'|\,|1-X_0^2|\le(1+\norm{X_0}_\infty^2)\mathcal E/\jap k$, uniformly in $k$ and $r$.

\begin{lemma}\label{lem:off}
\begin{enumerate}[label=(\roman*)]
\item If the spectral radius of $\mathsf M_k$ is at most $e^{\pi/\ell}$, the solution with zero data satisfies $|\mathsf s_k(t)|\le C\ell\int_0^t|F_k|$ for $t\le\ell$.
\item Otherwise there are $\mu_k\ge1/\ell$ and real linear coordinates $(y_k,z_k)$ of $\mathsf s_k$, with bounded time-dependent coefficients depending only on $|k|$, such that
\[
y_k'=\mu_ky_k+F_kq_k,\quad z_k'=-\mu_kz_k+F_k\tilde q_k,\quad|q_k|+|\tilde q_k|\le C,\quad|\mathsf s_k|\le C\ell(|y_k|+|z_k|).
\]
\end{enumerate}
Case \textup{(ii)} occurs for only finitely many $k\in r\Z^3$.
\end{lemma}
\begin{proof}
(i) By Cayley--Hamilton $\mathsf M_k^j=S_{j-1}\mathsf M_k-S_{j-2}I$ with the Chebyshev polynomials of the second kind $S_j$ evaluated at $\frac12\operatorname{tr}\mathsf M_k$, and $|S_j|\le C(j+1)$ for $j\le\ell/\pi+1$ if the spectral radius is at most $e^{\pi/\ell}$.

(ii) Now $\mathsf M_k$ has real eigenvalues $\pm e^{\pm\pi\mu_k}$. Let $e^{-\mu_kt}q_k$ and $e^{\mu_kt}\tilde q_k$ be the corresponding solutions, with $q_k,\tilde q_k$ $\pi$-periodic up to sign and normalised by $|q_k|+\jap k^{-1}|q_k'|=1$ at $t=0$. The coordinates are their Wronskians with $\varphi_k$, without the exponential factors:
\[
y_k=\varphi_k'q_k-\varphi_k(q_k'-\mu_kq_k),\qquad z_k=\varphi_k'\tilde q_k-\varphi_k(\tilde q_k'+\mu_k\tilde q_k).
\]
Since Wronskians are constant for $F_k=0$, this gives the stated equations. It remains to invert the map $\mathsf s_k\mapsto(y_k,z_k)$. Its entries are bounded. Its determinant is a Wronskian, hence constant in $t$, and at $t=0$ it equals the sine of the angle between the two eigenvectors of $\mathsf M_k$ up to factors bounded above and below. This angle is at least $c/\ell$: if $v_1,v_2$ are unit eigenvectors with eigenvalues $\lambda,\lambda^{-1}$, then
\[
|\lambda-\lambda^{-1}|\le\big(\norm{\mathsf M_k}+1\big)\min(|v_1-v_2|,|v_1+v_2|)\quad\text{and}\quad|\lambda-\lambda^{-1}|\ge\frac c\ell .
\]
This gives $|\mathsf s_k|\le C\ell(|y_k|+|z_k|)$. Finally, $X_0$ is bounded, so $\operatorname{tr}\mathsf M_k=2\cos\pi|k|+O(1/|k|)$. Hence $|\operatorname{tr}\mathsf M_k|\le2+C/|k|$ and $\mu_k\to0$ as $|k|\to\infty$, so $\mu_k\ge1/\ell$ for only finitely many $k\in r\Z^3$.
\end{proof}

\subsection{The fields \texorpdfstring{$U$}{U} and \texorpdfstring{${\mathsf v^\circ}$}{V}}

\begin{lemma}\label{lem:Y}
Let $U,{\mathsf v^\circ}$ have zero data and suppose that on $[0,t]$, $t\le\ell$, $\norm{\Phi}_{H^1}+\norm{\Phi_t}_2+|X|+|X'|\le C_1$. If $r\ell^2\le c(C_1)$, then $\sup\norm Y_6\le Cr\ell$ and $\sup E_U^{1/2}\le C\ell$ on $[0,t]$.
\end{lemma}
\begin{proof}
Let $\mathsf u=\sup E_U^{1/2}$ and $\mathsf w=\sup\norm{\nabla\mathsf v^\circ}_2$ on $[0,t]$. The energy inequality for $U$ gives $\mathsf u\le C\ell(1+\sup\norm Y_6)$. Since $Y=\mathsf v^\circ-\iota U$ and $\iota\le r$, Sobolev's inequality gives
\begin{equation}\label{eq:Ybd}
\sup\norm Y_6\le C(\mathsf w+r\mathsf u+r),
\end{equation}
where the mean of $U$ is included: it satisfies $|\bar U''|\le Cr^3(1+\norm Y_6)$, so its contribution to $\norm{\iota U}_6$ is $\le Cr^{7/2}\ell^2(1+\norm Y_6)$.

It remains to estimate $\mathsf w$. The difficulty is that $\mathsf v^\circ_t$ may be as large as $s$, so in the energy identity for $\mathsf v^\circ$ the source cannot be paired with $\mathsf v^\circ_t$. We therefore move the time derivative to the source, which varies on the time scale one. Write the source as $\Phi^2(X+Y)=\Phi^2(X-\iota U)+\Phi^2\mathsf v^\circ$. Then
\begin{align*}
\frac d{dt}\Big[\frac1{2s^2}\norm{\mathsf v^\circ_t}_2^2+\frac12\norm{\nabla\mathsf v^\circ}_2^2\Big]&=-\iota\jap{\Phi^2(X-\iota U),\mathsf v^\circ_t}-\frac\iota2\jap{\Phi^2,\partial_t(\mathsf v^\circ)^2}\\
&=-\frac d{dt}\Big[\iota\jap{\Phi^2(X-\iota U),\mathsf v^\circ}+\frac\iota2\jap{\Phi^2,(\mathsf v^\circ)^2}\Big]\\
&\quad+\iota\jap{\partial_t(\Phi^2(X-\iota U)),\mathsf v^\circ}+\iota\jap{\Phi\Phi_t,(\mathsf v^\circ)^2}.
\end{align*}
In the last line $\mathsf v^\circ_t$ no longer appears. The functions $\Phi\Phi_tX$, $\Phi^2X'$, $\Phi^2U_t$ and $\Phi\Phi_tU$ are bounded in $L^{6/5}$ by $C$, $C$, $C\mathsf u$ and $C\norm U_6$, and $\norm U_6\le C\mathsf u$ up to the negligible contribution of the mean; further $|\jap{\Phi\Phi_t,(\mathsf v^\circ)^2}|\le C\norm{\mathsf v^\circ}_6^2\le C\mathsf w^2$. The term $\frac\iota2\jap{\Phi^2,(\mathsf v^\circ)^2}$ is nonnegative. Integrating in time from zero data,
\[
\tfrac12\mathsf w^2\le Cr(1+\ell)(1+r\mathsf u)\,\mathsf w+Cr\ell\,\mathsf w^2 .
\]
For $r\ell^2$ small this gives $\mathsf w\le Cr\ell(1+r\mathsf u)$. Inserting this in \eqref{eq:Ybd} and in the bound for $\mathsf u$ we get $\mathsf u\le C\ell$ and $\norm Y_6\le Cr\ell$.
\end{proof}

\subsection{Conclusion}

Start the reference solution at $t_0=-\frac\pi2$, where $X_0(t_0)=0$, and relabel this time as $0$. Let $\Phi=\Phi_0+\varphi$, $X=X_0+x$. Then \eqref{eq:sc} gives
\begin{equation}\label{eq:err}
\begin{aligned}
&\varphi_{tt}-\Delta\varphi+X_0^2\varphi+2X_0x\Phi_0=F,\qquad x''+Q_0x+2X_0\jap{\Phi_0,\varphi}=h_0,\\
&F=-x^2\Phi_0-(2X_0x+x^2)\varphi-(2XY+Y^2)\Phi-r^2m^2\Phi,\\
&h_0=-\norm\varphi_2^2X-2\jap{\Phi_0,\varphi}x-\int\Phi^2Y .
\end{aligned}
\end{equation}

\emph{Data.} $U$, ${\mathsf v^\circ}$ and their time derivatives vanish; $x(0)=x'(0)=0$; $\varphi$ and $\varphi_t$ vanish except for the coordinates $y_k(0)$ of Lemma~\ref{lem:off}(ii), which are free parameters subject to $y_{-k}=\bar y_k$, while $z_k(0)=0$. Put $|y|^2=r^3\sum|y_k|^2$. Since $X(0)=0$, we have $v(0)=0$. The data are trigonometric polynomials, hence smooth.

\emph{Parameters.} Let $\ell$ be any number with
\begin{equation}\label{eq:param}
\ell_0\le\ell\le\eta r^{-1/9},
\end{equation}
where $\eta\in(0,1)$ will be chosen small, let $\mathsf D(t)=\norm\varphi_{H^1}+\norm{\varphi_t}_2+|x|+|x'|$ and put
\begin{equation}\label{eq:param2}
\mathsf D_*=K r\ell^{5},\qquad\varkappa=r\ell+\mathsf D_*^2,\qquad\varrho=K_1\ell\varkappa .
\end{equation}
Here $\mathsf D_*$ is the size of the error that we allow, $\varkappa$ will be the size of the forcing, and $\varrho$ that of the unstable coordinates. As long as $\mathsf D\le\mathsf D_*\le1$, Lemma~\ref{lem:Y} and Sobolev's inequality give for the terms in \eqref{eq:err}
\begin{equation}\label{eq:Fbd}
\norm F_2+|h_0|\le C_F(r\ell+\mathsf D_*^2)=C_F\varkappa ,
\end{equation}
where $r\ell$ comes from $Y$ (and the mass term) and $\mathsf D_*^2$ from the quadratic terms.

\emph{Closing the estimates.} Suppose that $\mathsf D\le\mathsf D_*$ and $|y|\le\varrho$ on $[0,t]$, $t\le\ell$. We estimate the parts of the error in turn.

(1) \emph{Frequencies $k\notin\Sigma$, no instability.} By Lemma~\ref{lem:off}(i) they contribute at most $C\ell\int\norm F_2\le C\ell^2\varkappa$.

(2) \emph{Unstable frequencies.} In Lemma~\ref{lem:off}(ii) the coordinate $z$ decays, so $|z|\le C\ell\varkappa$, while $|y|\le\varrho=K_1\ell\varkappa$ by assumption. The change of coordinates costs a factor $\ell$, and the contribution is at most $C(1+K_1)\ell^2\varkappa$.

(3) \emph{The oscillator.} Since $\jap{\Phi_0,\varphi}$ involves only $k\in\Sigma$, the restriction of \eqref{eq:err} to $\Sigma$ is the system \eqref{eq:lin}. In Proposition~\ref{prop:lin}, $|h|\le|h_0|+C\int\norm F_2\le C\ell\varkappa$, so $\norm h_{L^2(0,\ell)}\le C\ell^{3/2}\varkappa$ and
\[
|x|+|x'|\le C\ell^{3/2}\cdot\ell^{3/2}\varkappa=C\ell^3\varkappa .
\]

(4) \emph{Frequencies $k\in\Sigma$.} The propagators are bounded and the forcing is $-2X_0x\Phi_0+F$, so this part of $\varphi$ is at most $C\ell(\sup|x|+\varkappa)\le C\ell^4\varkappa$.

The last bound is the largest one. With a constant $C_2$ that does not depend on $K,K_1,\eta$,
\[
\mathsf D\le C_2(1+K_1)\,\ell^4\varkappa=C_2(1+K_1)\big(r\ell^5+\ell^4\mathsf D_*^2\big)=C_2(1+K_1)\Big(\frac1K+K\,r\ell^9\Big)\mathsf D_* .
\]
The linear part of the forcing gives $1/K$, which is small if $K$ is large; the quadratic part gives $Kr\ell^9$, which is small because of the restriction $\ell\le\eta r^{-1/9}$. Fix $K_1$ as in \eqref{eq:outward} below, then $K=4C_2(1+K_1)$, and then $\eta$ with $\eta^9\le K^{-2}$. We obtain $\mathsf D\le\frac12\mathsf D_*$. Moreover $\mathsf D_*\le K\eta^5r^{4/9}\to0$ as $r\to0$, uniformly in $\ell$, and at time $0$, where only $y$ is nonzero, (2) gives $\mathsf D(0)\le\frac12\mathsf D_*$.

\emph{Shooting.} So the bootstrap can fail only through the unstable coordinates $y$, on which we have no a priori bound. If there are none, we are done. Otherwise they satisfy $y_k'=\mu_ky_k+F_kq_k$ with $\mu_k\ge1/\ell$, and we choose $y(0)$ in three steps.

First, \emph{the flow points outward on the sphere $|y|=\varrho$}. With $C_F'=C_F\sup_k|q_k|$, which does not depend on $K$, $K_1$ or $\eta$,
\begin{equation}\label{eq:outward}
\tfrac12\tfrac d{dt}|y|^2\ge\tfrac1\ell\varrho^2-C_F'\varkappa\varrho=(K_1-C_F')\varkappa\varrho>0\qquad\text{if }K_1>C_F' .
\end{equation}

Second, \emph{the exit time is continuous}. The vector $y$ lives in a finite-dimensional real space $E$, that of the finitely many $y_k$ with $y_{-k}=\bar y_k$; this condition is preserved because $q_k,\tilde q_k$ are real and depend only on $|k|$. Let $\mathsf K=\{y\in E:|y|\le\varrho\}$ and, for $y(0)\in\mathsf K$, let $T(y(0))$ be the first time at which $|y|=\varrho$. Up to this time the estimates above hold. For fixed $s$ the solution depends continuously on $y(0)$~\cite[Section~2]{PaperI}, and by \eqref{eq:outward} the sphere is crossed transversally. So $T$ is continuous where it is finite, and $T=0$ on $\partial\mathsf K$.

Third, \emph{not every trajectory leaves}. If $T(y(0))<\ell$ for every $y(0)\in\mathsf K$, then $y(0)\mapsto y(T(y(0)))$ would be a continuous retraction of the ball $\mathsf K$ onto its boundary, which contradicts Brouwer's theorem. So there is a $y(0)\in\mathsf K$ for which $|y|\le\varrho$ and $\mathsf D\le\mathsf D_*$ on all of $[0,\ell]$. We fix this solution.

\emph{Radiation.} Since $U$ has zero data, $(U_t+i|D|U)(\ell)=e^{i\ell|D|}\int_0^\ell e^{-it|D|}\Phi^2(X+Y)dt$, and
\[
\Big\|\int_0^\ell e^{-it|D|}\big[\Phi^2(X+Y)-\Phi_0^2X_0\big]dt\Big\|_2\le C\ell(\mathsf D_*+r\ell)\le CKr\ell^{6}\le Cr^{1/3}.
\]
By Proposition~\ref{prop:ref}(c), $2E_U(\ell)\ge(c_0^{1/2}\ell^{1/4}-Cr^{1/3})^2\ge\frac12c_0\ell^{1/2}$ once $s$ is large, uniformly in $\ell$. So \eqref{eq:Escal} gives
\begin{equation}\label{eq:finalE}
E_u(r\ell)\ge c\,r\,\ell^{1/2}\qquad\text{for all }\ell_0\le\ell\le\eta r^{-1/9}.
\end{equation}
Let $\kappa_0=(2\pi)^{3/4}A^{-1/2}$, so that $r=\kappa_0s^{-1/2}$, and put $\ell=L/\kappa_0$, i.e. $r\ell=Ls^{-1/2}$. Then \eqref{eq:finalE} is \eqref{eq:breakdown} for $\kappa_0\ell_0\le L\le c_1s^{1/18}$ with $c_1=\eta\kappa_0^{8/9}$, at the time $t=Ls^{-1/2}$. For $1\le L\le\kappa_0\ell_0$ the left side of \eqref{eq:breakdown} is at least its value for $L=1$, which is $\ge c_1's^{-1/2}$ with $c_1'>0$ by the lower bound in Theorem~\ref{thm:short}(a) with $L=1$ and $Z=0$; this gives \eqref{eq:breakdown} with a smaller constant.

\emph{Budgets.} By \eqref{eq:Hscal} and Proposition~\ref{prop:ref}(a), $H\le C_3A^2/g^2$ with $C_3$ independent of $A$ and $s$. Choosing $A\in(0,1]$ with $C_3A^2/g^2\le H_*$ we get $H\le H_*$; moreover $\norm{\phi(0)}_2\le Cs^{-1/2}\le M_*$ for $s$ large. Together with $u_0=u_1=0$ and $\bar v_0=0$ this shows that the data belong to $D_s(0)$. \qed

\begin{remark}\label{rem:exponent}
The exponent $17/36$ comes from the condition $r\ell^9\lesssim1$, that is, from quadratic errors around a fixed reference orbit. Treating the phase and the action of $X$ as slowly evolving variables should allow much longer coherence times; we do not pursue this here.
\end{remark}

\section{Open problems}\label{sec:discII}
\begin{enumerate}[label=(\arabic*)]
\item What is the order of $\sup_{D_s(Z)}\sup_{t\le T}E_u$, and does it tend to $0$ as $s\to\infty$? The corresponding question for the effective system is the growth rate of $\hat v$, for which $c\,\ell^{1/2}\le\hat v(\ell)\le C\ell^3$ for $\ell\ge1$.
\item Does $\sup_{D_s(Z)}E_u(T)$ exceed the order $s^{-1/2}$ at a prescribed time $T$? Does the order $s^{-1/2}$ persist on $[0,T]$ for families generated by a single concentration profile?
\end{enumerate}

\section*{Declarations}
\emph{Code availability.} The programs for Proposition~\ref{prop:n2} (\texttt{mathieu\_ball.py}, \texttt{verify\_n2.py}, with the output \texttt{verify\_n2\_output.log}) are provided as ancillary files.

\emph{Use of AI tools.} The proofs, the text and the programs were produced primarily by large language models (Anthropic Claude and OpenAI ChatGPT), over many rounds of revision directed by the author, who posed the questions and set the goals. The arguments were checked repeatedly by separate AI agents. No human has checked the proofs, and no specialist has reviewed them yet. There is no formal verification in a proof assistant. The author takes responsibility for the content.

\emph{Funding and competing interests.} This work received no external funding. The author declares no competing interests.

\emph{Acknowledgements.} This paper is part of AVEN, a research project initiated and directed by the author. The name was proposed by ChatGPT in a discussion with the author on 1 October 2026. The model grew out of questions about the early universe; the paper makes no cosmological claim.

\end{document}